\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundred and fifth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\dn}{\operatorname{dn}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\K}{\mathbf K}
\newcommand{\GG}{\mathcal G}
\newcommand{\MM}{\mathcal M}

\newcommand{\QQ}{\mathcal Q}
\newcommand{\pow}[2]{P_{#1}(#2)}
\newcommand{\sm}[1]{\operatorname{Re} #1}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\LL}{\mathcal L}
\newcommand{\op}[1]{\lVert#1\rVert}
\allowdisplaybreaks[1]
\title[CGI 105 --- Rank-one perturbations and Mazur maps]{CGI 105 --- Rank-One Perturbations Give the Sharp Leading Constants for Mazur Maps at Small Exponents}
\hypersetup{pdftitle={CGI 105 — Rank-One Perturbations Give the Sharp Leading Constants for Mazur Maps at Small Exponents}}

\begin{document}
\begin{abstract}
Real symmetric matrices with a positive rank-one difference give
the sharp leading constants for Mazur maps from \(S_p\) to \(S_q\)
as \(p\) tends to zero with \(q>0\) fixed. The best H\"older
constant raised to the power \(q\) is asymptotic to
\(2^{q+1}\mathcal M_q/p\). A ratio of complete integrals determines
\(\mathcal M_q\). Its unique maximizer is an endpoint for \(q\le1\)
and lies in the interior for \(q>1\). At \(q=1\) the constant
is \(2/(\pi p)+O(1)\). For all partial sums of singular-value
powers we obtain one leading profile with uniform additive error
\(O_q(p^{\min(q,1/q)/2})\) after multiplication by \(p\).
The same profile holds for quasicommutators. A related estimate
controls every positive moment of the leading singular values in
a Sylvester equation up to an additive multiple of the displacement rank.
\end{abstract}
\maketitle

\section{A rank-one input and its images}\label{s:intro}

Take two real symmetric matrices \(T,S\) with \(T-S\) positive
of rank one and \(\|T-S\|=1\). Keep the sign of each eigenvalue and
raise its absolute value to the power \(p=1/10000\). This is the
Mazur map to \(S_1\). Denote the difference of the resulting matrices
by \(W\). Two explicit pairs give the following bounds.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Order & \(\rank(T-S)\) & \(\rank W\) & \(\sum_j s_j(W)\)\\
\midrule
\(2\) & \(1\) & \(2\) & \(>3.9973\)\\
\(200\) & \(1\) & \(200\) & \(>371.53\)\\
\bottomrule
\end{tabular}
\end{center}
In the second pair \(s_{200}(W)>1.7336\). Every matrix of rank
at most \(199\) approximates \(W\) with error greater than \(1.7336\) in
operator norm. Both inputs have eigenvalues of both signs. The
construction in Section~\ref{s:finite} uses a grid of Gaussian integer
norms. We first give the general estimates.

\subsection{Power sums and their optimal constants}

For a matrix \(A=V|A|\) in polar form, let
\[
 M_{p,q}(A)=V|A|^{p/q},\qquad
 \phi_\theta(t)=\sgn(t)|t|^\theta,\quad \phi_\theta(0)=0.
\]
On self-adjoint matrices the Mazur map \(M_{p,q}\) is the functional
calculus of \(\phi_{p/q}\). For \(0<s<\infty\) use
\[
 \pow{s,k}{A}=\sum_{j=1}^k s_j(A)^s,\qquad
 \|A\|_s^s=\tr |A|^s .
\]
The singular values are in decreasing order, extended by zeros.
We use the ordinary trace, the operator norm \(\|\cdot\|\), and
write \(k=\infty\) for the full sum. We work first with finite
matrices of arbitrary orders.

Let \(0<p<q<\infty\), \(\theta=p/q\). Define
\begin{equation}\label{e:constant}
 C_{p,q,k}=\sup_{A\ne B}
 \frac{\pow{q,k}{M_{p,q}(A)-M_{p,q}(B)}}{\pow{p,k}{A-B}} .
\end{equation}
The supremum runs over all complex rectangular pairs of like size.
Write \(C^{(1)}_{p,q,k}\) for its restriction to real symmetric
pairs with \(A-B\) positive of rank one. A third constant is
\begin{equation}\label{e:quasi}
 C^{\rm qc}_{p,q,k}
 =\sup \frac{\pow{q,k}{\phi_\theta(T)X-X\phi_\theta(S)}}
            {\pow{p,k}{TX-XS}} ,
\end{equation}
where \(T,S\) are self-adjoint, \(\|X\|\le1\), and \(TX\ne XS\).
Here \(X\) may act between spaces of different dimensions.
For \(k=\infty\), the number \(C_{p,q,\infty}^{1/q}\) is the
best constant in
\begin{equation}\label{e:holder}
  \|M_{p,q}(A)-M_{p,q}(B)\|_q
  \le C_{p,q,\infty}^{1/q}\|A-B\|_p^{p/q}.
\end{equation}
By homogeneity it is the same on the unit ball of \(S_p\).

\subsection{A transition at output exponent one}
In the complete elliptic integral
\[
 \K(c)=\int_0^{\pi/2}\frac{\dd u}{\sqrt{1-c^2\sin^2 u}}
\]
the argument is the modulus. With \(c'=\sqrt{1-c^2}\), put
\begin{equation}\label{e:m}
 m_q(c)=\frac1{2\pi\K(c)}
   \int_0^{\pi/2} (1-(c')^2\sin^2 u)^{(q-1)/2}\dd u,\qquad
 x(c)=\frac{\K(c')}{2\pi\K(c)} .
\end{equation}
Take endpoint limits, so \(x(0)=\infty\) and \(x(1)=0\).
Write \(\MM_q=\max_{0\le c\le1}m_q(c)\).

\begin{thm}\label{t:full}
For fixed \(0<q<\infty\), as \(p\downarrow0\),
\begin{equation}\label{e:full}
 C_{p,q,\infty}\sim \frac{2^{q+1}\MM_q}{p}.
\end{equation}
The same formula holds for \(C^{(1)}\) and \(C^{\rm qc}\).
The maximizer \(c_q\) of \(m_q\) is unique. For \(0<q\le1\),
\[
 c_q=0,\qquad
 \MM_q=\frac{\Gamma(q/2)}{2\pi^{3/2}\Gamma((q+1)/2)} .
\]
For \(q>1\), \(0<c_q<1\). At \(q=1\) each of the three
constants is \(2/(\pi p)+O(1)\).
\end{thm}

For example, \(q=3\) gives \(m_3(c)=(1+c^2)/(8\K(c))\).
Table~\ref{tab:values} gives numerical values from
\eqref{e:m}. The proof determines the maximizer by a scalar
equation and does not use the table.
\begin{table}[ht]
\caption{The coefficient of \(1/p\) in the power sum.}\label{tab:values}
\centering
\begin{tabular}{rrrr}
\toprule
\(q\)& \(c_q\)&\(\MM_q\)&\(2^{q+1}\MM_q\)\\\midrule
\(1/2\)&0&0.265670&0.751428\\
1&0&0.159155&0.636620\\
\(3/2\)&0.474958&0.129381&0.731891\\
2&0.652313&0.116299&0.930396\\
3&0.800961&0.102742&1.643864\\
4&0.864422&0.095250&3.048000\\\bottomrule
\end{tabular}
\end{table}

\subsection{All partial sums}
The function \(x(c)\) decreases strictly on \((0,1)\).
Define \(F_q\) on \([0,\infty)\) by
\begin{equation}\label{e:F}
 F_q(x(c))=m_q(c)\quad(c_q\le c\le1),\qquad
 F_q(v)=\MM_q\quad(v\ge x(c_q)).
\end{equation}
It is increasing in the weak sense, strictly concave until
it reaches its maximum, and \(F_q'(0+)=1\). For \(0\le b\le\infty\) set
\begin{equation}\label{e:g}
 \GG_q(b)=\sup_{\substack{h\ge0\\\int_0^\infty h(s)\dd s\le b}}
      \int_0^\infty \ee^{-s}F_q(h(s))\dd s ,
\end{equation}
with measurable \(h\). In particular, \(\GG_q(\infty)=\MM_q\).
The optimizer at any finite positive budget is described after
Lemma~\ref{l:support}.

\begin{thm}\label{t:all}
Let \(D_{p,q,k}\) stand for any one of
\(C_{p,q,k},C^{(1)}_{p,q,k},C^{\rm qc}_{p,q,k}\).
For fixed \(q>0\) set \(\eta_q=\min(q,1/q)/2\). Then
\begin{equation}\label{e:add}
 pD_{p,q,k}=2^{q+1}\GG_q(pk/2)+O_q(p^{\eta_q})
\end{equation}
uniformly in \(1\le k\le\infty\) as \(p\downarrow0\).
There is also a uniform relative estimate,
\begin{equation}\label{e:rel}
 D_{p,q,k}=(1+o_q(1))\frac{2^{q+1}}p\GG_q(pk/2).
\end{equation}
In particular \(D_{p,q,k}\sim 2^q k\) when \(pk\to0\).
\end{thm}

For scalars the supremum in \eqref{e:constant} is \(2^{q-p}\).
Indeed, at fixed radii \(a,b\) the squared distance of
the images is affine in the squared distance \(t\) of the inputs.
The comparison with \(2^{2-2\theta}t^\theta\) follows by concavity
from the two collinear endpoints. Theorem~\ref{t:all} shows how
a single nonzero singular value of the perturbation can contribute
the asymptotic scalar maximum at each of \(o(1/p)\) positions.

\subsection{Background and method}
Ricard \cite[Theorem~3.2 and Propositions~5.1--5.2]{ric} proved
H\"older estimates for the signed and absolute powers and for
Mazur maps, including the quasi-Banach range. Huang, Sukochev
and Zanin \cite[Corollary~7.2]{hsz} obtained quasicommutator
estimates for a general class of functions in symmetric spaces.
Taking the \(q\)-convexification of a Ky Fan norm there already
gives finiteness in \eqref{e:quasi}. We determine the leading
constants for the signed powers as \(p\) tends to zero.
The corresponding questions in the Banach range and near
\(p=q\) are studied in \cite{diagonal}.

We use a Sylvester equation with a right side of small rank.
Beckermann and Townsend \cite{bt} bounded individual singular
values for matrices of low displacement rank by Zolotarev
numbers. The partial sum problem for the first power and its
connection with a means inequality appear in \cite{means}.
We include the determinant argument in a form that treats
every positive power. A logarithmic potential yields the exact
limiting moment for each local density of singular values.
For \(q>1\), a horizontal supporting line decides the density
beyond which further singular values give no gain.

Two features of the signed problem are essential. First,
only pairs of spectral values of opposite signs contribute to
the leading constant. Second, the two resulting rectangular
blocks have to be realized by the same perturbation. A reflection
built from one positive Cauchy matrix gives both blocks,
with a positive rank-one difference. It also gives the bounded
remainder in Theorem~\ref{t:full} for the trace norm.

\section{An extremal problem for logarithmic potentials}\label{s:potential}

For \(0<t,d\le1\) write
\[
 \QQ(t,d)=\log\left|\frac{t+d}{t-d}\right| .
\]
The kernel is zero if just one argument is zero. Isolated
logarithmic poles will occur only in integrals. In this section
\(0<c<1\), \(a=c^2\), and
\[
 \dd\nu_a(y)=\frac{\dd y}{\pi\sqrt{(y-a)(1-y)}}\quad(a<y<1).
\]
We construct two measures on \((c,1)\). The first has a
constant potential there. The second gives the supporting
lines for \(F_q\).

\subsection{A constant potential}
Put
\begin{equation}\label{e:mu}
 \dd\mu_c(t)=\frac{\dd t}{2\pi\K(c)\sqrt{(t^2-a)(1-t^2)}} .
\end{equation}
The substitution \(t^2=1-(1-a)\sin^2 u\) gives
\begin{equation}\label{e:moments}
 \mu_c((c,1))=x(c),\qquad \int t^q\dd\mu_c(t)=m_q(c).
\end{equation}
Moreover
\begin{equation}\label{e:eq}
 \int\QQ(t,d)\dd\mu_c(t)
 \begin{cases}
 <1/2,&0\le d<c,\\
 =1/2,&c\le d\le1.
 \end{cases}
\end{equation}
Indeed the potential vanishes at zero. Its derivative away from
the endpoints of the support is
\[
 \frac{1}{2\K(c)}\pv\int\frac{\dd\nu_a(y)}{y-d^2}.
\]
Substitution of \(y=(a+u^2)/(1+u^2)\) gives
\[
 \pv\int\frac{\dd\nu_a(y)}{y-d^2}=
 \begin{cases}
 ((a-d^2)(1-d^2))^{-1/2},&0<d<c,\\
 0,&c<d<1 .
 \end{cases}
\]
Integration to \(c\) gives \(1/2\).
Here and below the potentials are continuous up to both endpoints.
For fixed \(c>0\) the densities belong to \(L^{3/2}\), and
translations of the logarithm are continuous locally in \(L^3\).
At an interior pole the derivative formula follows by subtracting
the value of the density at the pole in a symmetric neighborhood.

\subsection{The supporting measures}
Set
\begin{equation}\label{e:b}
 f(x)=q x^{(q-1)/2},\qquad
 b_a(x)=f(x)-\int(1-y)\frac{f(y)-f(x)}{y-x}\dd\nu_a(y),
 \quad x>0.
\end{equation}
At a repeated argument use the derivative. Introduce the
possibly signed measure
\begin{equation}\label{e:sigma}
 \dd\sigma_c(t)=\frac1\pi\sqrt{\frac{t^2-a}{1-t^2}}\,b_a(t^2)\dd t,
 \qquad c<t<1,
\end{equation}
and define
\begin{align}
 P_c(d)&=\int\QQ(t,d)\dd\sigma_c(t),\notag\\
 \lambda(c)&=\int_0^c\sqrt{\frac{a-t^2}{1-t^2}}\,b_a(t^2)\dd t .
                                                       \label{e:lambda}
\end{align}

\begin{lem}\label{l:potential}
For \(0\le d\le1\),
\begin{equation}\label{e:gap}
 d^q-P_c(d)=
 \int_0^{\min(d,c)}\sqrt{\frac{a-t^2}{1-t^2}}\,b_a(t^2)\dd t .
\end{equation}
If \(\lambda(c)\ge0\), then \(\sigma_c\) has a strictly positive
density on \((c,1)\) and
\begin{equation}\label{e:majorant}
 P_c(d)\ge(d^q-\lambda(c))_+ .
\end{equation}
Equality holds on \([c,1]\) and the inequality is strict
on \((0,c)\).
\end{lem}

\begin{proof}
For \(z\) outside \([a,1]\) consider
\[
 G(z)=\sqrt{\frac{a-z}{1-z}}\int\frac{(1-y)f(y)}{y-z}\dd\nu_a(y),
\]
with square root positive to the left of \(a\).
The arcsine integral used in \eqref{e:eq} gives
\[
 G(z)=f(z)-\sqrt{\frac{a-z}{1-z}}\,b_a(z)
\]
in a slit neighborhood of \([a,1]\) and for \(0<z<a\).
To see this, split \(f(y)=f(z)+(f(y)-f(z))\) and take
the analytic branch of \(f\) near the positive axis. The
divided difference in \eqref{e:b} is analytic there. The
imaginary part of the upper boundary value of \(G\) at \(x\)
in \((a,1)\) is \(\pi\sigma_c'(\sqrt x)\), where the prime
denotes the density. The lower limit is its complex conjugate.
The Cauchy formula around the slit gives
\[
 G(z)=\int_a^1\frac{\sigma_c'(\sqrt x)}{x-z}\dd x .
\]
Indeed \(G\) vanishes at infinity and the singularities at
the endpoints are at most inverse square roots. The real part
at \(z=d^2+i0\) is \(P_c'(d)\), by the substitution \(x=t^2\).
Integrating this derivative proves \eqref{e:gap}.

For \(0<q\le1\), the integrand subtracted in \eqref{e:b}
is nonpositive. Thus \(b_a>0\). For \(q>1\), put
\(u=(q-1)/2\). Then \(b_a(x)/f(x)\) increases strictly, because
\[
 \frac{(y/x)^u-1}{y-x}=
  \frac{u}{x}\int_0^1(1-v+vy/x)^{u-1}\dd v
\]
decreases strictly in \(x\). In fact the logarithmic derivative
of the integrand including \(1/x\), multiplied by \(x\), is at
most \(-\min(1,u)\). If \(\lambda(c)\ge0\), this forces
\(b_a(a)>0\). The integral in \eqref{e:gap} first decreases
and then increases, or increases throughout, until \(d=c\).
On \(0<d<c\) it is strictly less than \(\lambda(c)\), and
\(P_c(d)>0\). This proves all assertions.
\end{proof}

\begin{lem}\label{l:support}
For \(0<q\le1\), \(\lambda(c)>0\) on \((0,1)\).
For \(q>1\) the equation \(\lambda(c)=0\) has one solution
\(c_q\in(0,1)\), with \(\lambda(c)>0\) for \(c_q<c<1\).
With \(c_q=0\) in the first case, \(c_q\) is the unique
maximizer in \eqref{e:m}. For \(v\ge0\),
\begin{equation}\label{e:support}
 F_q(v)=\inf_{\substack{0<c<1\\\lambda(c)\ge0}}
       \{\lambda(c)v+\tfrac12\sigma_c((c,1))\}.
\end{equation}
\end{lem}

\begin{proof}
If \(q>1\), then \(b_a(a)<0\) for small \(a\).
Indeed \(f(a)\to0\), and the integral in \eqref{e:b}
has a positive lower bound already on \(1/2<y<3/4\).
Thus \(\lambda(c)<0\) there. For every \(q>0\), \(\lambda\)
is continuous on \((0,1)\) and \(\lambda(c)\to1\) as \(c\to1\).
For this limit, \(b_a(x)\to f(x)\) at every \(x>0\).
On \(x\le1/4\), \(a\ge1/2\), use the bound \(C_q(1+f(x))\),
and elsewhere use the bounded difference quotient. These
bounds are integrable in \eqref{e:lambda}. The same argument
on compact subintervals proves continuity.

For any \(c\) with \(\lambda(c)\ge0\), integrate
\eqref{e:majorant} against \(\mu_b\), \(0<b<1\), and use
\eqref{e:eq}. We obtain
\begin{equation}\label{e:tangent}
 m_q(b)\le\lambda(c)x(b)+\tfrac12\sigma_c((c,1)).
\end{equation}
Equality holds at \(b=c\). It is strict for \(b<c\) by
Lemma~\ref{l:potential}, and for \(b>c\) by the strict part of
\eqref{e:eq} on \((c,b)\). In particular two distinct horizontal
supporting lines are impossible. This proves existence and
uniqueness of \(c_q\) for \(q>1\). Strictness persists at \(b=0\)
for the horizontal line. Indeed, fix \(0<u<v<c_q\). The difference
\(P_{c_q}(d)-d^q\) has positive minimum on \([u,v]\) by
Lemma~\ref{l:potential}, and \eqref{e:mu} bounds
\(\mu_b([u,v])\) below by a positive constant for \(0<b<u\).
The resulting gap in \eqref{e:tangent} survives the limit \(b\downarrow0\).
For \(q\le1\) positivity is
immediate from \eqref{e:b}. In that case \eqref{e:tangent}
with its strict inequality shows that \(m_q(c)\) increases
as \(c\) decreases to zero. The value at zero follows by
a beta integral.

Taking \(b=c\) in \eqref{e:tangent} gives \eqref{e:support}
at \(v=x(c)\) for all admissible \(c\). For \(q>1\) the
horizontal line gives the remaining part by nonnegativity
of all the slopes. At \(v=0\), let \(c\to1\) and use
\(m_q(c)\to0\).
\end{proof}

It follows that \(F_q\) is nondecreasing and concave.
The strict inequalities in \eqref{e:tangent} give strict
concavity on its increasing part. Since \(x'(c)<0\),
its derivative at \(x(c)\) is \(\lambda(c)\) on this part.
By \eqref{e:moments}, \(m_q(c)/x(c)\to1\) as \(c\to1\).
Thus \(F_q'(0+)=1\). At the other end the derivative
tends to zero by boundedness or the horizontal tangent.
For \(0<b<\infty\), the maximizer in \eqref{e:g} is
\begin{equation}\label{e:allocation}
 h(s)=
 \begin{cases}
   (F_q')^{-1}(\tau\ee^s),&0\le s<\log(1/\tau),\\
   0,&s\ge\log(1/\tau),
 \end{cases}
\end{equation}
using the inverse on the increasing part. The mass varies
continuously and strictly from infinity to zero as \(\tau\)
increases from zero to one, by substitution \(v=\tau\ee^s\).
The tangent bound proves optimality at mass \(b\).
In particular \(\GG_q\) is continuous and increasing,
\(\GG_q(b)\le\min(b,\MM_q)\), and
\(\GG_q(b)/b\to1\) at zero by taking \(h=\sqrt b\) on
\([0,\sqrt b]\). Constant densities on growing intervals give
\(\GG_q(b)\to\MM_q\) at infinity.

\subsection{Uniform control of the measures}
For \(\beta=\min(q,1/2)\) and all \(c\) with \(\lambda(c)\ge0\)
we have, for measurable \(E\subset(0,1)\),
\begin{equation}\label{e:mass}
 \sigma_c(E)\le C_q |E|^\beta .
\end{equation}
Here and below \(C_q\) without further indices denotes a
finite bound depending only on \(q\) and may change from
line to line. If \(q\ge1\), use \(b_a\le f\) in \eqref{e:sigma}.
For \(0<q<1\), put \(w=(1-q)/2\). For \(x\ge a\) estimate
the absolute value of the divided difference in \eqref{e:b}
divided by \(f(x)\). For \(a<y<x\) it is at most
\(x^{w-1}y^{-w}\), and for \(y>x\) at most \(1/y\).
These estimates use \(1-z^w\le1-z\) for \(0\le z\le1\).
The first integral against \((1-y)\dd\nu_a(y)\) is bounded
by \(C_q x^{w-1}(x-a)^{1/2-w}\). Split the second at \(2x\)
to bound it by \(C_q x^{-1/2}\). It follows that
\[
 0\le \sigma_c'(t)\le
 C_q\,t^{\min(0,q-1)}(1-t^2)^{-1/2}.
\]
Integrating on the two half intervals, moving each set toward
its singular endpoint, gives \eqref{e:mass}.

\subsection{How the maximizer moves}
The change at \(q=1\) can be quantified directly from the
two integrals. The limits here concern the scalar coefficient
of Theorem~\ref{t:full}, where \(p\) has already tended to zero.

\begin{prop}\label{p:movement}
As \(q\downarrow1\) from above, \(c_q\sim2(q-1)\).
As \(q\to\infty\),
\begin{equation}\label{e:move}
 q(1-c_q^2)\log q\longrightarrow4,\qquad
 \frac1{2\MM_q}=\log q+\log\log q+\log4+1+o(1).
\end{equation}
\end{prop}

\begin{proof}
Let \(u=(q-1)/2\), write \(a=c^2\), and denote the numerator
integral in \eqref{e:m} by \(I_q(a)\). As \(u\downarrow0\),
\(I_q(a)\to\pi/2\) uniformly in \(a\) by comparison with the
integrals at 0 and 1. Thus \(c=c_q\to0\). Substituting
\(\cot t=cz\) in the differentiated integral gives
\[
 I_q'(a)=u c^{2u-1}\int_0^\infty
        (1+z^2)^{u-1}(1+c^2z^2)^{-u-1}\dd z
   \sim \tfrac\pi2 u c^{2u-1}.
\]
For \(u\le1/4\) the integrand is dominated by
\((1+z^2)^{-3/4}\). At the maximum \(I_q'(a)/I_q(a)\)
equals the logarithmic derivative of \(\K(\sqrt a)\) in \(a\),
which tends to \(1/4\). Hence \(c^{1-2u}\sim4u\), giving
the first limit.

For large \(q\) put \(t=1-a\), \(J(t)=2I_q(1-t)/\pi\),
\(B(t)=2\K(\sqrt{1-t})\). We minimize \(B(t)/J(t)\),
whose minimum is \(1/(2\MM_q)\). For \(t\downarrow0\)
the convergent expansion in \cite[Eq.~19.12.1]{dlmf} gives
\[
 B(t)=\log(16/t)+O(t\log(1/t)),\qquad B'(t)\sim-1/t .
\]
The choice \(t=1/(q\log q)\) gives an upper bound
\((1+o(1))\log q\) for the minimum. At its minimizer we have
\(J(t)\le C(qt)^{-1/2}\), by comparison with a Gaussian
using \(\sin x\ge2x/\pi\) on \([0,\pi/2]\). Since \(B(t)\ge\pi\),
this gives \(qt=O((\log q)^2)\), so \(B(t)\ge(1-o(1))\log q\).
Consequently \(B(t)\sim\log q\) and \(J(t)\to1\).
Integration over \([\pi/4,\pi/2]\) shows that \(qt\to0\).
Now \(J'(t)\sim-q/4\) by differentiation under the integral,
and \(J(t)=1-qt/4+o(qt)\). The equation \(B'/B=J'/J\)
gives \(qt\log q\to4\). Substitution into \(B/J\) yields
the second assertion of \eqref{e:move}.
\end{proof}

\section{A sharp moment bound for a Sylvester equation}\label{s:syl}

For \(L>0\) set
\[
 \LL_q(k,L)=L F_q(k/L),\qquad \LL_q(k,0)=0 .
\]
For \(k=\infty\) use \(L\MM_q\). Formula~\eqref{e:support}
expresses \(\LL_q\) as an infimum of linear forms in \(k,L\)
with nonnegative coefficients. It is nondecreasing and Lipschitz
in the two variables, with constants \(1,C_q\) by
\eqref{e:mass} and the slopes of \(F_q\).

\begin{thm}\label{t:syl}
Let \(H\ge aI>0,\ K\ge0,\ \|U\|\le1\), and put \(Y=HU+UK\).
For every \(q>0\) there is a \(\gamma=\gamma(q)>0\) such that,
with \(y_j=s_j(Y)/a\), \(\log^+0=0\),
\begin{align}
 \Lambda&=\sum_{j\le k}\log^+y_j,\qquad
 R=\sum_{j\le k}\min(1,y_j^\gamma),\notag\\
 \pow{q,k}{U}&\le\LL_q(k,\Lambda)+C_qR .\label{e:individual}
\end{align}
Under the constraints \(\rank Y\le r\) and \(\|Y\|\le aB\),
\(B>1\), the supremum over all dimensions satisfies
\begin{equation}\label{e:rank}
 \sup\pow{q,k}{U}=\LL_q(k,r\log B)+O_q(r).
\end{equation}
This holds uniformly in \(a,B,k,r\) for \(r\ge1\).
The lower bound uses \(H=K>0,\ U,Y\ge0\).
\end{thm}

The proof of \eqref{e:individual} uses the comparison of two
determinants as in \cite{means}. The weight in \eqref{e:sigma}
can now be singular at both ends, and \(q\) need not be at least
one. We give the details, including a short trace estimate that
avoids partitioning the spectrum of the compressed coefficient.

\subsection{A distribution estimate}
For a matrix \(Z\) let \(n_u(Z)\) count its singular values
strictly larger than \(u\). If \(D\) is Hermitian, \(B_0\)
is a compatible matrix and \(u>0\), then
\begin{equation}\label{e:count}
 \int_{\R} n_u(B_0^*(t-D)^{-1}B_0)\dd t
                   =\frac2u\tr B_0^*B_0 .
\end{equation}
Indeed, let \(N_D(t)\) count the eigenvalues of \(D\) above \(t\).
Compute the negative inertia of the block matrix with diagonal
blocks \(t-D,uI\) and upper right block \(B_0\) in two ways.
Off a finite set the number of eigenvalues of the resolvent
compression above \(u\) is \(N_{D+B_0B_0^*/u}(t)-N_D(t)\).
For those below \(-u\) the count is \(N_D(t)-N_{D-B_0B_0^*/u}(t)\).
The integrals of the differences are the corresponding trace
differences. We suppress identity factors in scalar shifts.

\subsection{Determinant comparison}
Divide \(H,K,Y\) by \(a\) and take \(k<\infty\), adjoining
trivial summands as necessary. Take the first \(k\) left and
right singular vectors of \(U\) as the columns of \(V_1,V_2\).
On this space put
\[
 D=\diag(s_j(U))_{j\le k},\quad
 G=(V_1^*HV_1+V_2^*KV_2)/2,\quad C=V_1^*YV_2 .
\]
Then \(0\le D\le I,\ G\ge I/2,\ GD+DG=\sm C\) and
\(s_j(C)\le y_j\). Use the exponents
\[
 \beta=\min(q,1/2),\qquad \delta=\beta/8,\qquad
 m=1/\delta,\qquad \gamma=(1+2m)^{-1}.
\]
One has
\begin{equation}\label{e:energy}
 2\tr G^{-1}D^2\le 2\tr G^{-1}D
   =\tr G^{-1}(\sm C)G^{-1}\le 8R .
\end{equation}
In fact \(G^{-1}(\sm C)G^{-1}=G^{-1}D+DG^{-1}\)
has norm at most four. Its \(j\)-th singular value is also
at most \(4y_{\lceil j/2\rceil}\), by approximating \(C\)
by a matrix of rank \(\lceil j/2\rceil-1\) before taking
the Hermitian part. Summing proves \eqref{e:energy}.

Let \(V\) be a unitary diagonalizing \(\sm C\) in decreasing
order. By the min--max principle \(\sm C\le V\diag(y_j)V^*\).
Write
\[
 w_j=\min(1,y_j^\gamma),\quad
 \Psi=\diag(w_j^{1/2}),\quad W=\diag(w_j^m),\quad
 J=\diag(\max(1,y_j)^{1/2}).
\]
Then \(\Psi WJ=\diag(\sqrt{y_j})\). For \(0<t<1\) outside
the spectrum of \(D\), put
\[
 A(t)=tG^{-1/2}(t-D)^{-1}V\Psi .
\]
The identity
\[
 (t+D)G(t+D)=(t-D)G(t-D)+2t\sm C
\]
gives, by taking a determinant ratio,
\begin{align}
 2\sum_{j\le k}\QQ(t,s_j(U))
 &\le\log\det(I+2JWA(t)^*A(t)WJ/t)\notag\\
 &\le\Lambda+\sum_{j\le k}\log(1+2 w_j^{2m}s_j(A(t))^2/t).
                                                   \label{e:det}
\end{align}
In the last step take out \(J\) on both sides and use \(J^{-2}\le I\).
The product of the first \(i\) singular values of \(A(t)W\)
is bounded by the product of the first \(i\) singular values
of each factor, by exterior powers. Apply increasing convex
comparison to the logarithms with the function
\(z\mapsto\log(1+2\ee^{2z}/t)\).
For clarity, weak partial sum inequalities imply the corresponding
inequalities for sums of \((z-u)_+\) by maximizing over the
prefix length. Integration against the second derivative gives
the comparison here. Zero singular values follow by continuity.

Split \(A(t)=G^{-1/2}V\Psi+A_1(t)\), where
\[
 A_1(t)=G^{-1/2}D(t-D)^{-1}V\Psi.
\]
This is a block of the matrix in \eqref{e:count} with
\(B_0=[DG^{-1/2},V\Psi]\). By \eqref{e:energy},
\(\tr B_0^*B_0\le5R\), whence
\[
 |\{t:s_j(A(t))>\sqrt2+u\}|\le 10R/(ju).
\]
Combining this with \eqref{e:mass} and integrating the distribution
function at exponent \(4\delta<\beta\) gives
\[
 \int s_j(A(t))^{4\delta}\dd\sigma_c(t)
 \le C_q(1+(R/j)^{4\delta}),\qquad
 \int t^{-2\delta}\dd\sigma_c(t)\le C_q .
\]
For the first integral split at \(u=R/j\) when \(R>0\).
If \(R=0\), \eqref{e:energy} already gives \(D=0\).
Since \(\log(1+z)\le C_\delta z^\delta\) for \(z\ge0\),
Cauchy--Schwarz bounds the integral of the sum of logarithms
in \eqref{e:det} by
\[
 C_q\sum_{j\le k}w_j^2(1+(R/j)^{2\delta})\le C_q' R .
\]
Here \(2m\delta=2\). Sum the powers with \(w_j\le1\) up to
\(j\le R\), then use \(w_j^2\le w_j\) on the remaining indices.
By \eqref{e:majorant},
\[
 \pow{q,k}{U}
 \le k\lambda(c)+\tfrac12\Lambda \sigma_c((c,1))+C_q R .
\]
Taking the infimum proves \eqref{e:individual}. The upper
bound in \eqref{e:rank} follows by monotonicity.

\subsection{Cauchy matrices on a geometric grid}
For \(v>0,\ h=1/v\), write
\begin{equation}\label{e:toeplitz}
 S_h=\sum_{j\in\mathbb Z}\sech(jh/2),\qquad
 W_n(h)=\left(\frac{\sech((i-j)h/2)}{S_h}\right)_{0\le i,j<n}.
\end{equation}
The numerator is a Gram matrix of the functions
\(\sqrt{2b_j}\ee^{-b_j t}\) on the positive half-line, with
\(b_j=\ee^{jh}\). Hence \(0<W_n(h)<I\), the strict upper
bound following from the row sums. Integral comparison gives
\begin{equation}\label{e:sum}
 \max(1,\pi/h)\le S_h\le1+2\pi/h .
\end{equation}

\begin{lem}\label{l:lattice}
For \(0<v\le x(c_q)\),
\begin{equation}\label{e:lattice}
 \tr W_n(1/v)^q\ge nF_q(v)/v-C_q .
\end{equation}
For \(0<q\le1\) the error term can be taken to be zero.
\end{lem}

\begin{proof}
Choose \(c\) with \(x(c)=v\). The Fourier series of the Jacobi
elliptic function \(\dn\) gives the symbol of \eqref{e:toeplitz},
\[
 f_h(u)=\sum_{j\in\mathbb Z}\frac{\sech(jh/2)}{S_h}\ee^{iju}
  =\dn(\K(c')u/\pi,c'),\qquad S_h=2\K(c')/\pi .
\]
Indeed the nome is \(\exp(-\pi\K(c)/\K(c'))=\ee^{-h/2}\).
The normalizing identity follows by evaluation at \(u=0\).
Changing variables to the Jacobi amplitude on \(0\le u\le\pi\)
gives, by \eqref{e:m},
\begin{equation}\label{e:moment}
 \frac v{2\pi}\int_{-\pi}^{\pi}f_h(u)^q\dd u=m_q(c).
\end{equation}
See \cite[Eqs.~22.2.1, 22.11.3 and 22.16.3]{dlmf}.

The Toeplitz matrix compresses multiplication by \(f_h\)
to the first \(n\) nonnegative Fourier modes.
For \(q\le1\) apply scalar concavity to the spectral measure
of each of its orthonormal eigenvectors under this multiplication
operator. Their squared moduli sum pointwise to \(n\) with
normalized circle measure. This proves the assertion in that case.

For \(q>1\) we have \(h\ge1/x(c_q)>0\). Replace every truncated
shift of order \(j\) in the matrix by its cyclic counterpart.
The trace norm of the difference of the matrices is bounded by
\(\sum_{j\in\mathbb Z}|j|\sech(jh/2)/S_h\le C_q\), since the
two shifts differ on at most \(\min(|j|,n)\) coordinate vectors.
The cyclic matrix has eigenvalues \(f_h(2\pi j/n)\).
Both matrices are positive contractions. The traces of their
\(q\)-th powers differ by at most \(q\) times their trace norm
distance. This follows by integrating the trace derivative
along the segment between them, first for polynomials and then
by uniform approximation of the derivative. Finally \(f_h^q\)
has total variation at most two on the circle, so the error
of summation in \eqref{e:moment} is bounded by two after
multiplication by \(n/v\).
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{t:syl}]
Suppose \(\ell=\log(B/4)>1\), and take
\[
 v=\min(k/(r\ell),x(c_q)),\qquad
 n=\lfloor\ell v\rfloor,\qquad h=1/v .
\]
We may use finite \(k\), taking a limit for the full sum.
Take \(r\) copies of \(U=W_n(h)\) and
\(H=K=\diag(a\ee^{jh})_{0\le j<n}\).
On each copy \(Y\) is positive of rank one, of norm
\[
 \frac{2a(\ee^{nh}-1)}{S_h(\ee^h-1)}\le aB
\]
by \eqref{e:sum}. Since \(rn\le k\) and \(F_q(v)\le v\),
Lemma~\ref{l:lattice} gives the lower bound
\(\LL_q(k,r\ell)-O_q(r)\). The Lipschitz bound in \(L\)
allows us to replace \(\ell\) by \(\log B\).
If \(n=0\) or \(\log(B/4)\le1\), the proposed main term
is already \(O_q(r)\).
\end{proof}

\section{Signed powers and the upper bound}\label{s:up}

Write \(Y=TX-XS,\ y_j=s_j(Y),\ Q_k=\pow{p,k}{Y}\)
for \eqref{e:quasi}. We assume \(p\) is sufficiently small
in terms of \(q\), so that \(\theta\le1/2\) and
\(p\le\gamma(q)/2\) with \(\gamma(q)\) as in
Theorem~\ref{t:syl}. All estimates hold for finite \(k\),
and we may take limits for \(k=\infty\).

For \(s\ge1\) the quantity \(\pow{s,k}{Z}^{1/s}\) is a norm,
by the Ky Fan inequalities and convex comparison.
For \(0<s\le1\), \(\pow{s,k}{Z}\) itself is subadditive.
For the full sum and \(0<s<1\), integrate the subadditive
functions
\[
 \sum_j\min(s_j(Z),b)=
 \min_{Z=Z_1+Z_2}\big(\|Z_1\|_1+b\rank Z_2\big)
\]
against \(s(1-s)b^{s-2}\dd b\). The equality follows by
truncating a singular value decomposition and by singular
value interlacing for a perturbation of rank \(\rank Z_2\).
For a partial sum, compress both summands to the leading
singular vectors of their sum before applying the full inequality.

\subsection{The cost of replacing the absolute powers}
Let
\[
 F=\phi_\theta(T)X-X\phi_\theta(S),\qquad
 E=|T|^\theta X-X|S|^\theta .
\]
For \(t\ne0\) write \(R_t=(T+it)^{-1}X-X(S+it)^{-1}\). Then
\begin{equation}\label{e:r}
 s_j(R_t)\le\min(1/|t|,y_j/t^2).
\end{equation}
The resolvents have a common center \(-i/(2t)\) and radius
\(1/(2|t|)\) in operator norm. The second bound follows from
\(R_t=-(T+it)^{-1}Y(S+it)^{-1}\).
Scalar integration gives
\begin{align}
 F&=\frac{\cos(\pi\theta/2)}{\pi}
            \int_\R |t|^\theta R_t\dd t,\label{e:odd}\\
 E&=\frac{\sin(\pi\theta/2)}{i\pi}
            \int_\R |t|^\theta\sgn(t)R_t\dd t .
                                                       \label{e:even}
\end{align}
For \eqref{e:odd} pair the two signs of \(t\) and integrate
\(2t^\theta x/(x^2+t^2)\) on the half-line.
In \eqref{e:even} the constant terms cancel when one writes
\(-t^2/(x^2+t^2)=x^2/(x^2+t^2)-1\).
Both integrals of the differences converge in norm.

\begin{lem}\label{l:even}
Uniformly in \(k\) one has
\begin{align}
 \pow{1,k}{F}&\le
 \frac{2\cos(\pi\theta/2)}{\pi\theta(1-\theta)}
                 \sum_{j\le k} y_j^\theta,\label{e:trace}\\
 \pow{q,k}{E}&\le C_q Q_k\max(1,p^{q-1}).\label{e:smallE}
\end{align}
Also \(\|F\|\le(2+o(1))y_1^\theta\) as \(\theta\downarrow0\).
\end{lem}

\begin{proof}
Integrating \eqref{e:r} proves \eqref{e:trace} and the
same inequality for \(E\) with sine instead of cosine.
The resulting factor for \(E\) is bounded. The inequalities
for every partial sum imply \eqref{e:smallE} for \(q\ge1\)
by convex comparison.

For \(q<1\), take \(d=2^m,\ m\in\mathbb Z\) and
\(d\le t\le 2d\). With \(t_0=3d/2\) expand
\[
 R_t=(I+i(t-t_0)(T+it_0)^{-1})^{-1}\,
 R_{t_0}\,(I+i(t-t_0)(S+it_0)^{-1})^{-1}.
\]
Both geometric series have norm ratio at most \(1/3\).
For indices \(i,j\ge0\) the integrated term of
\eqref{e:even} is a scalar multiple of
\((T+it_0)^{-i} R_{t_0}(S+it_0)^{-j}\).
Its singular values are bounded by
\(C\theta d^\theta 3^{-i-j}\min(1,y_l/d)\) at position \(l\),
by \eqref{e:r}. Apply the subadditivity just proved and
use the same estimate for the negative interval. We get
\[
 \pow{q,k}{E}\le
 C_q\theta^q\sum_{l\le k}\sum_{m\in\mathbb Z}
          2^{mp}\min(1,y_l/2^m)^q\le C_q p^{q-1}Q_k .
\]
For the last inequality split the two geometric series at \(y_l\).

For the operator norm take \(y_1=1\) by scaling.
The integral in \eqref{e:odd} over \(|t|\le b\) has norm
at most \(2b^\theta\). Indeed each scalar function there is
bounded by \(b^\theta\), using
\(\int_0^\infty 2|x|/(x^2+t^2)\dd t=\pi\) for \(x\ne0\).
The remaining norm is \(O(b^{\theta-1})\). Take \(b=1/\theta\).
\end{proof}

\subsection{Opposite signs}
Put \(H=|T|\), \(K=|S|\), and let \(J_T,J_S\) be the sign
operators of \(T,S\), choosing the positive sign at zero.
Use \(P_\pm,Q_\pm\) for the sign projections of \(T,S\).
Then
\begin{equation}\label{e:sign}
 U=P_+XQ_-+P_-XQ_+,\qquad F=2J_T H^\theta U+EJ_S .
\end{equation}
The two summands of \(U\) act between mutually orthogonal
spaces, and \(\|U\|\le1\). Each solves a Sylvester equation
with coefficients \(H,K\) and right side the corresponding
compression of \(Y\) up to sign.

Set \(L=p^{-1/2}\) and, for \(m\in\mathbb Z\), put
\[
 a_m=\ee^{mL},\qquad b_m=\ee^{(m+1)L},\qquad
 I_m=[a_m,b_m).
\]
In each sign block of \(U\) keep the parts with both spectra
in \(I_m\), summed over \(m\). Call the resulting direct sum
\(U_0\) and write \(V=H^\theta(U-U_0)\).
Zero on the left contributes nothing, and zero on the right
is included in the lower part of the next estimate.

\begin{lem}\label{l:off}
One has \(\pow{q,k}{V}\le C_q Q_k/(pL)\).
\end{lem}

\begin{proof}
Fix a sign and a row interval \(I_m\), and write
\(a=a_m,\ b=b_m\). Let \(Z\) be the part with \(K<a\)
and write \(Y_0=HZ+ZK\) on the restricted spaces. Then
\[
 Z=(H+a/2)^{-1}Y_0+(H+a/2)^{-1}Z(a/2-K).
\]
The last term has \(j\)-th singular value at most \(s_j(Z)/3\).
The first term has norm at most \(4/3\) and \(j\)-th singular
value at most \(2y_j/(3a)\). For \(K\ge b\) use
\(Z=Y_0(K+b/2)^{-1}+(b/2-H)Z(K+b/2)^{-1}\) instead.
Consequently for the union \(V_m\) of the discarded parts in
row \(m\), including both signs and the factor \(H^\theta\),
\begin{equation}\label{e:row}
 \pow{s,k}{V_m}\le C_s b_m^{s\theta}
       \sum_{j\le k}\min(1,y_j/a_m)^s\qquad(0<s\le1).
\end{equation}
The bound also holds for a restriction of the row.
We will repeatedly use, for fixed \(s>0\), \(p<s/2\) and \(pL\le1\),
\begin{equation}\label{e:geo}
 \sum_{m\in\mathbb Z} b_m^p\min(1,y/a_m)^s
                         \le C_s y^p/(pL).
\end{equation}
This follows by splitting at \(a_m=y\). For \(q\le1\),
sum \eqref{e:row} with \(s=q\) and apply \eqref{e:geo}.

For \(q>1\) cut the rows once more at \(H=w\).
The part with \(H<w\) has norm at most \(2w^\theta\)
since \(\|U_0\|\le1\). Thus for \(t=2w^\theta\),
\[
 \sum_{j\le k}(s_j(V)-t)_+
 \le C\sum_{m:\,t<2b_m^\theta}
       b_m^\theta\sum_{j\le k}\min(1,y_j/a_m).
\]
We used the trace estimate in \eqref{e:row} for the upper
rows. Integrate against \(q(q-1)t^{q-2}\dd t\) and apply
\eqref{e:geo} with \(s=1\).
\end{proof}

\subsection{Allocation of positions among intervals}
Choose \(k_m^+,k_m^-\) leading positions in the two diagonal
blocks at \(m\) that together give the first \(k\) singular
values of \(H^\theta U_0\). Their sum over the signs and
intervals is at most \(k\). Write
\[
 r_m=\#\{j\le k:y_j\ge a_m\},\qquad
 R_m=\sum_{j\le k}\min(1,(y_j/a_m)^\gamma).
\]
For either sign the local right side has norm at most \(2b_m\).
In Theorem~\ref{t:syl} its \(\Lambda\) is at most
\((L+\log2)r_m\), and \(R\le R_m\). Replacing \(L+\log2\)
by \(L\) costs \(O_q(R_m)\). By concavity of \(F_q\) and
\eqref{e:geo},
\begin{equation}\label{e:allocated}
 \pow{q,k}{H^\theta U_0}
 \le 2\sum_{m:r_m>0}b_m^p Lr_m F_q(d_m)+O_q(Q_k/(pL)),
 \qquad d_m=\frac{k_m^++k_m^-}{2Lr_m}.
\end{equation}
If \(r_m=0\), the local main term is zero even when the
block has some of the first \(k\) positions.

Split \(r_m\) into one unit for every \(j\le k\) with
\(y_j\ge a_m\). For \(y_j>0\) let \(M_j=\lfloor\log(y_j)/L\rfloor\).
Assign density \(d_m\) on
\([(M_j-m)pL,(M_j-m+1)pL)\) for every \(m\le M_j\).
The mass is at most \(pk/2\), and for any \(s\) on this
interval \(b_m^p\le y_j^p\ee^{2pL-s}\). Hence
\begin{equation}\label{e:diag}
 \frac p{Q_k}\pow{q,k}{H^\theta U_0}
 \le 2\ee^{2pL}\GG_q(pk/2)+O_q(1/L).
\end{equation}
If the first \(k\) values of \(y_j\) come in equal pairs
and \(k\) is even, every positive \(r_m\) is at least two.
The same calculation then uses the smaller budget \(pk/4\).

Combine \eqref{e:diag}, Lemmas~\ref{l:even} and \ref{l:off},
and \eqref{e:sign}. For \(q\le1\) the scaled error
in the power sum is \(O_q(pL+1/L+p^q)\).
For \(q>1\) first use the norm triangle inequality scaled by
\((p/Q_k)^{1/q}\). The scaled leading norm is bounded, so taking
the \(q\)-th power gives error
\(O_q(pL+L^{-1/q}+p^{1/q})\). With \(L=p^{-1/2}\) the first
error is \(O_q(p^{q/2})\) and the second is \(O_q(p^{1/(2q)})\).
This proves the upper bound in \eqref{e:add} for \eqref{e:quasi}.

For \eqref{e:constant} take \(X=I\) and use the self-adjoint
dilations
\[
 T=\begin{pmatrix}0&A\\A^*&0\end{pmatrix},\qquad
 S=\begin{pmatrix}0&B\\B^*&0\end{pmatrix}.
\]
The upper right blocks of their signed powers are the Mazur
images. Both the input and output singular values occur twice.
At length \(2k\) the paired version of \eqref{e:diag} gives
budget \(p(2k)/4=pk/2\). This proves the same upper bound
for all three constants.

\section{The rank-one construction}\label{s:lower}

We realize two large contributions in \eqref{e:sign} by one
pair \(T,S\) with \(T-S\ge0\) of rank one. Throughout this
section all matrices can be real. For a matrix \(B\) abbreviate
\[
 \mathcal N(B)=p\tr|B|^q .
\]
If \(q\le1\), \(|\mathcal N(B)-\mathcal N(C)|\le\mathcal N(B-C)\).
If \(q>1\) and \(\mathcal N(C)\) is bounded, an error of at most
\(\rho\le1\) in the scaled norm
\(\mathcal N(B-C)^{1/q}\) changes the scaled power sum by
\(O_q(\rho)\), with the bound on \(\mathcal N(C)\) understood.

\subsection{Reflection across a graph}
Suppose that \(H>0,\ 0<Z<I,\ HZ+ZH=uu^*\) with \(u\ne0\).
Put
\begin{align}
 L_0&=(I-Z^2)^{1/2},\qquad D=L_0(I+Z)^{-1},\qquad K=DHD,
                                                          \label{e:ref1}\\
 T&=\diag(H,-K),\quad
 J=\begin{pmatrix} Z&L_0\\L_0&-Z\end{pmatrix},\qquad S=-JTJ .
                                                          \label{e:ref2}
\end{align}
The matrix \(J\) is a self-adjoint unitary fixing the columns
of \(\binom I D\). We have
\begin{equation}\label{e:rankone}
 T-S=(TJ+JT)J=\binom I D uu^*(I,D).
\end{equation}
Indeed \(L_0D=I-Z\) and \(L_0=(I+Z)D\), so
\(HL_0-L_0K=(HZ+ZH)D\), and
\(KZ+ZK=D(HZ+ZH)D\).
In particular \(\|T-S\|\le2\|u\|^2\).

Take \(X=I\) in \(E,F\) of Section~\ref{s:up}.
Write \(A=H^\theta,\ B=K^\theta\). Then
\begin{align}
 FJ&=\begin{pmatrix} AZ+ZA&AL_0-L_0B\\
               L_0A-BL_0&BZ+ZB\end{pmatrix},\label{e:FJ}\\
 EJ&=\begin{pmatrix} AZ-ZA&AL_0-L_0B\\
               BL_0-L_0A&ZB-BZ\end{pmatrix}.             \label{e:EJ}
\end{align}
Thus the difference of the two off-diagonal blocks of \(EJ\)
is \(L_0(A-B)+(A-B)L_0\).

\begin{lem}\label{l:copies}
Assume \(\|u\|\) is bounded, \(L_0\ge lI>0\), and set
\(W=FJ-\diag(2AZ,2AZ)\). Then
\[
 \mathcal N(W)\le C_q
 \begin{cases}
 p^q l^{q-2},&0<q\le1,\\
 p l^{-q},&q>1 .
 \end{cases}
\]
The constant can depend on the bound for \(\|u\|\).
\end{lem}

\begin{proof}
By \eqref{e:smallE} and \eqref{e:rankone},
\(\mathcal N(E)\le C_q\max(p,p^q)\).
All the errors in \eqref{e:FJ} are sums of blocks of \(EJ\)
and products of \(A-B\) with contractions. It suffices to
estimate the inverse of \(V\mapsto L_0V+VL_0\).
For \(L_0V+VL_0=C\) use
\[
 V=\tfrac12\sum_{j=0}^\infty\mathcal R^j(C),\qquad
 \mathcal R(C)=\tfrac12((I-L_0)C+C(I-L_0)).
\]
This gives \(\|V\|_q\le\|C\|_q/(2l)\) for \(q\ge1\).
For \(q<1\) expand the \(j\)-th iterate. The \(j+1\)
nonnegative binomial weights sum to one, hence the sum of their
\(q\)-th powers is at most \((j+1)^{1-q}\).
Subadditivity gives
\[
 \mathcal N(V)\le 2^{-q}\mathcal N(C)
    \sum_{j\ge0}(j+1)^{1-q}(1-l)^{jq}
      \le C_q l^{q-2}\mathcal N(C).
\]
The block formulas now prove the claim.
\end{proof}

\subsection{Varying the density of a Cauchy matrix}
Fix finite \(k\), and let \(h\) be a density in \eqref{e:g}
of mass at most \(pk/2\).
We may truncate \(h\) at \(\min(1/p,x(c_q))\) at a cost
\(O_q(p^{\eta_q})\) in the objective. For \(q>1\) this is
immediate from the constant part of \(F_q\) for small \(p\).
For \(0<q\le1\) use
\begin{equation}\label{e:trunc}
  x(c)\le C/c,\qquad 0\le m_q(0)-m_q(c)\le C_q c^{q/2}
                                      \quad(0<c<1/2).
\end{equation}
The first estimate follows from the defining integrals.
In the numerator of \eqref{e:m}, the part with
\(\cos u<\sqrt c\) has size \(O_q(c^{q/2})\) for the
integrals at both \(0\) and \(c\). On the complement the
relative change of the integrand is \(O_q(c)\), and
\(\K(c)=\K(0)+O(c^2)\). If \(x(c)=1/p\), then \(c\le Cp\),
which proves the truncation claim.

We first treat fixed \(q\ne1\). Section~\ref{s:nogap} deals with
the trace norm. Put
\begin{equation}\label{e:grid}
 L=p^{-1/2},\qquad g=(16/q)\log(1/p),\qquad
 \eps=p^{\eta_q} .
\end{equation}
Assume \(g<L/2\). Let \(v_m\) be the average of the truncated
density on \([mpL,(m+1)pL)\), \(m\ge0\).
Place \(n_m=\lfloor (L-g)v_m\rfloor\) points in
\([mL,(m+1)L-g)\), starting at \(mL\) with spacing \(1/v_m\).
Omit empty blocks. The total number \(n\) satisfies
\(n\le L\sum_m v_m\le k/2\). Write \(z_i\) for the points
and \(w_i=1/S_{1/v_m}\) for their weights within block \(m\).
Set
\begin{equation}\label{e:Z}
 H=\diag(\ee^{-z_i}),\qquad
 Z_{ij}=(1-\eps)\sqrt{w_i w_j}\sech((z_i-z_j)/2).
\end{equation}
For a nonempty grid \(Z\) is positive definite and
\(HZ+ZH=uu^*\) with \(u_i=\sqrt{2(1-\eps)w_i\ee^{-z_i}}\).
Each interval of length one has bounded total weight,
by \eqref{e:sum} and the spacing. Thus \(\|u\|\) is bounded.

Let \(Z_0\) be the direct sum of the diagonal blocks of \(Z\).
Each equals \((1-\eps)W_{n_m}(1/v_m)\) in \eqref{e:toeplitz}.
The other entries have distances \(|z_i-z_j|\ge g\).
The Schur test with vector \((\sqrt{w_i})_i\) and
\(\sech(t/2)\le2\ee^{-|t|/2}\) yields
\begin{equation}\label{e:cross}
 \|Z-Z_0\|\le C\ee^{-g/2}.
\end{equation}
Indeed, after division by \(\sqrt{w_i}\) the weighted row sum
is bounded by a geometric sum over the unit intervals on
each side at distance at least \(g\).
It follows that \(Z\le(1-\eps/2)I\), so \(L_0\ge\sqrt{\eps/2}\,I\).
Also
\[
 p\sum_i\ee^{-pz_i}
 \le p\sum_{m\ge0}\ee^{-mpL} L/p\le C/p
\]
using \(v_m\le1/p\).
Consequently
\begin{equation}\label{e:errorZ}
 \mathcal N(H^\theta(Z-Z_0))
   \le C_q p^{-1}\ee^{-qg/2}\le C_q p^7 .
\end{equation}

On block \(m\) the least eigenvalue of \(H^\theta\) is
at least \(\ee^{-(m+1)L\theta}\). Apply Lemma~\ref{l:lattice}
and use \(F_q(v_m)\le v_m\) to obtain
\begin{align}
 \mathcal N(H^\theta Z_0)
 &\ge(1-\eps)^q p\sum_{m\ge0}\ee^{-(m+1)pL}
             \big((L-g)F_q(v_m)-C_q\big)\notag\\
 &\ge\int_0^\infty\ee^{-s}F_q(h(s))\dd s-O_q(p^{\eta_q}).
                                                   \label{e:lowerZ}
\end{align}
The first line holds also for empty blocks with a sufficiently
large \(C_q\). For the second, concavity bounds the average
of \(F_q\) by \(F_q\) of the average. The variation of the
exponential weight on each interval costs a factor at most
\(\ee^{pL}\), and the total losses in addition to truncation
are \(O_q(\eps+g/L+pL+1/L)\). Since \(\eta_q<1/2\) for
\(q\ne1\), the term \(g/L=(16/q)\sqrt p\log(1/p)\) is
\(O_q(p^{\eta_q})\). Also \(\ee^{-g/2}=p^{8/q}=o(\eps)\),
as required for the bound on \(L_0\).
The left side is bounded above by \(C_q\). Indeed, on each
block the Sylvester right side has rank at most one and norm
at most \(2\ee^{-mL}\), while \(H\ge\ee^{-(m+1)L}I\).
Apply \eqref{e:individual} to \(Z_0\) there and sum the
resulting \(O_q((1+L)\ee^{-mpL})\) with factor \(p\).

Now apply Lemma~\ref{l:copies} with \(l=\sqrt{\eps/2}\).
For \(0<q<1\) the error in the scaled power sum is
\[
 O_q(p^q\eps^{(q-2)/2})=O_q(p^{q/2+q^2/4}).
\]
For \(q>1\) the error in the scaled norm is
\[
 O_q(p^{1/q}\eps^{-1/2})=O_q(p^{3/(4q)}).
\]
In \eqref{e:errorZ} the corresponding costs are \(O_q(p^7)\)
and \(O_q(p^{7/q})\), respectively. The scaled norms for \(q>1\)
are bounded, so the mean value theorem transfers their errors to
the power sums. Each loss is \(O_q(p^{\eta_q})\). The two copies
of \(2H^\theta Z\) in Lemma~\ref{l:copies} supply the factor \(2^{q+1}\).
The matrix in \eqref{e:ref2} has order \(2n\le k\) and
the denominator is \(\|T-S\|^p\le C^p\). Combining
\eqref{e:rankone} and \eqref{e:lowerZ} gives
\[
 pC^{(1)}_{p,q,k}
 \ge 2^{q+1}\int_0^\infty\ee^{-s}F_q(h(s))\dd s
             -O_q(p^{\eta_q}).
\]
If all grid blocks are empty, \eqref{e:lowerZ} already
bounds the integral by the error. Take the supremum over
\(h\). The construction also works for the full sum by taking
arbitrarily large finite budgets, since its input has rank one.
Since \(C^p=1+O_q(p)\) for a fixed positive bound \(C\), the
denominator costs at most \(O_q(p)\) in the lower estimate.
This proves \eqref{e:add} and \eqref{e:full} for \(q\ne1\).

\subsection{Adjacent blocks}\label{s:nogap}
At \(q=1\) the gaps cost \(O(\sqrt p\log(1/p))\).
We remove them and control the row sums by changing individual
weights. Let \(k<\infty\), choose \(h\ge0\) of mass at most \(pk/2\)
and put \(h_0=\min(h,1/p)\). By \eqref{e:trunc} this truncation costs
\(O(\sqrt p)\). Write \(L=p^{-1/2}\), \(\Delta=pL=\sqrt p\) and
let \(v_m\) be the average of \(h_0\) over
\([m\Delta,(m+1)\Delta)\). In \(I_m=[mL,(m+1)L)\) take
\[
 n_m=\lfloor Lv_m\rfloor,\qquad
 z_{m,j}=mL+j/v_m,\qquad w_{m,j}=1/S_{1/v_m}
 \quad(0\le j<n_m).
\]
An empty block contributes no points. Relabel the points by \(i\).
Then \(n=\sum_m n_m\le L\sum_m v_m\le k/2\). By \eqref{e:sum},
the weights in a nonempty block are at most
\(\min(1,1/(\pi v_m))\). A half-open interval of length one
meets at most two blocks and contains at most \(v_m+1\) points
of each. Its total weight is at most four.

Define
\[
 A_{ij}=\sech((z_i-z_j)/2),\qquad
 r_i=\max\{1,\sum_jw_jA_{ij}\},\qquad \widetilde w_i=w_i/r_i,
\]
\[
 H=\diag(\ee^{-z_i}),\qquad
 Z_{ij}=(1-\Delta)\sqrt{\widetilde w_i\widetilde w_j}\,A_{ij}.
\]
For \(n>0\) the Gram representation preceding \eqref{e:sum}
with distinct parameters \(\ee^{-z_i}\) gives \(A>0\).
Taking \(s_i=\sqrt{w_i r_i}\) gives
\[
 (Zs)_i/s_i=(1-\Delta)\sum_j w_j A_{ij}/r_i\le 1-\Delta .
\]
The Schur test yields \(0<Z\le(1-\Delta)I\). Moreover,
\(HZ+ZH=uu^*\) with
\(u_i=\sqrt{2(1-\Delta)\widetilde w_i\ee^{-z_i}}\).
The unit-interval bound gives \(\|u\|\le C\) uniformly in \(p,k,h\).

Fix \(I_m=[a,b)\) and \(z_i\in I_m\). Extending the grid of this
block to a two-sided infinite progression gives weighted row sum one.
For points outside the block use \(\sech(t/2)\le 2\ee^{-|t|/2}\)
and sum over unit intervals outward from both ends. With
\(R=(1-\ee^{-1/2})^{-1}\) we get
\[
 r_i-1\le 8R\big(\ee^{-(z_i-a)/2}+\ee^{-(b-z_i)/2}\big).
\]
Summing inward from the same ends gives
\[
 \sum_{z_i\in I_m}(w_i-\widetilde w_i)
 \le\sum_{z_i\in I_m}w_i(r_i-1)\le64R^2.
\]
The mean of \(f_{1/v}\) in \eqref{e:moment} is the zeroth
Fourier coefficient \(1/S_{1/v}\). Since \(c_1=0\), this gives
\(F_1(v)=v/S_{1/v}\) for all \(v>0\), and \(F_1(0)=0\).
Rounding \(Lv_m\) down loses at most one original weight.
Consequently \(\sum_{z_i\in I_m}\widetilde w_i\ge LF_1(v_m)-C\)
even on empty blocks. Thus
\begin{align*}
 p\tr(H^p Z)
 &\ge (1-\Delta)p\sum_{m\ge0}\ee^{-(m+1)\Delta}(LF_1(v_m)-C)\\
 &\ge (1-\Delta)\ee^{-\Delta}
       \int_0^\infty \ee^{-s}F_1(h_0(s))\dd s-O(p/\Delta)\\
 &\ge \int_0^\infty \ee^{-s}F_1(h(s))\dd s-O(\sqrt p).
\end{align*}
The second line uses concavity of \(F_1\) and the factor
\(\ee^\Delta\) between the extreme exponential weights on a block.
The last uses boundedness and the truncation estimate. If \(n=0\),
the trace is zero and the objective is already \(O(\sqrt p)\).

For \(n>0\) use \eqref{e:ref1}--\eqref{e:ref2}. Rank-one
interlacing and \(H\le I\) give \(0\le\tr(H^p-K^p)\le1\).
Since \(DL_0=I-Z\), \eqref{e:EJ} and \eqref{e:smallE} give
\[
 \big|\tr((H^p-K^p)(I-Z))\big|
 =\big|\tr D(H^p L_0-L_0 K^p)\big|\le\|E\|_1\le C .
\]
Here \(Q_k=\|T-S\|^p\le C^p\) by \eqref{e:rankone}. Hence
\[
 \|F\|_1\ge\tr(FJ)
 =4\tr(H^p Z)-2\tr((H^p-K^p)Z)
 \ge 4\tr(H^p Z)-O(1)
\]
by \eqref{e:FJ}. As \(2n\le k\), the numerator includes this full
trace norm. Multiply by \(p\), divide by the input power sum and
take the supremum over \(h\) to conclude
\[
 p C^{(1)}_{p,1,k}\ge4\GG_1(pk/2)-O(\sqrt p).
\]
The same pairs work for both other suprema. Letting the finite
budget increase gives the full sum bound because every input has
rank one and \(\GG_1(b)\to\MM_1\) as \(b\to\infty\).
This proves \eqref{e:add} at \(q=1\). We prove the stronger
full trace estimate below.

\subsection{The short end of the range}
Suppose \(pk\to0\). Take \(n=\lceil k/2\rceil\),
\(h=4\log(1/(pk))\),
\[
 Z=(1-pk)W_n(h),\qquad H=\diag(\ee^{-jh})_{0\le j<n}.
\]
Then \(Z\to I\) in norm by summing the off-diagonal entries.
The rank-one right side is bounded, and
\(I\ge K\ge(pk/2)\ee^{-(n-1)h} I\). Thus \(H^\theta,K^\theta\)
both tend to \(I\) in norm, since \(pk\log(1/(pk))\to0\).
By \eqref{e:FJ} all \(2n\) singular values of \(F\) tend
to two uniformly. This gives \(C^{(1)}_{p,q,k}\ge(1-o(1))2^q k\).
The operator norm estimate in Lemma~\ref{l:even}, also applied
to self-adjoint dilations, gives the reverse bound for all
three constants using \(\pow{p,k}{Y}\ge y_1^p\).

Since \(\GG_q(b)/b\to1\) as \(b\downarrow0\), we obtain
\eqref{e:rel} when \(pk\to0\). When \(pk\) is bounded away
from zero, \eqref{e:add} gives \eqref{e:rel} directly. Every
sequence has a subsequence of one of these two types, proving
uniformity and Theorem~\ref{t:all}.

\subsection{A bounded remainder in the trace norm}
For \(q=1\) the upper bound follows from \eqref{e:trace}.
For the lower bound use the same construction as in the
preceding subsection with \(Z=W_n(h)\), \(0<h<1\), and
\(H=\diag(\ee^{-jh})_{0\le j<n}\).
The norm of \(T-S\) is bounded by \(4/(S_h(1-\ee^{-h}))\),
uniformly in \(n,h\). We allow the smallest eigenvalue of
\(L_0\) to approach zero.

The positive spectra of \(T,S\) are those of \(H,K\).
Because \(T-S\) is positive of rank one, interlacing gives
\(0\le\tr(H^p-K^p)\le1\). Since \(DL_0=I-Z\),
\[
 \tr((H^p-K^p)(I-Z))=\tr D(H^pL_0-L_0K^p)=O(1)
\]
by \eqref{e:EJ} and \eqref{e:smallE}. Taking the trace of
\eqref{e:FJ} gives
\[
 \|F\|_1\ge 4\tr H^p Z-O(1)
       =\frac{4(1-\ee^{-nhp})}{S_h(1-\ee^{-hp})}-O(1).
\]
Let \(n\to\infty\), then \(h\downarrow0\).
The Riemann sum \(hS_h\to2\pi\), so the main term tends
to \(2/(\pi p)\). Division by a factor at most \(C^p\)
changes the lower estimate by \(O(1)\). This proves the
remaining assertion of Theorem~\ref{t:full}.

\subsection{Two finite rank-one perturbations}\label{s:finite}
We prove the two bounds in the introduction. Fix \(q=1\),
\(p=1/10000\) and write \(F=\phi_p(T)-\phi_p(S)\).
Below we give the pairs before common rescaling. Dividing both
inputs by \(\|T-S\|\) gives the normalized output difference
\(W=F/\|T-S\|^p\).

\subsubsection{An example over the Gaussian integers}
Set $m=256$, $z=(m^2-1)/(m^2+1)$, $\ell=2m/(m^2+1)$ and
\[
 T=\diag(m^2,-1),\qquad
 J=\begin{pmatrix}z&\ell\\ \ell&-z\end{pmatrix},\qquad S=-JTJ .
\]
Then $J=J^*=J^{-1}$ and
\[
 T-S=2z\binom m1(m,1),\qquad \op{T-S}=2(m^2-1).
\]
Multiplication by $m^2+1$ clears all denominators. Conjugating both scaled matrices
by $\diag(1,i)$ gives entries in $\mathbb Z[i]$ and preserves the normalized singular
values. Oddness gives $FJ=\phi_p(T)J+J\phi_p(T)$. With $a=m^{2p}$ this equals
\[
 \begin{pmatrix}2az&(a-1)\ell\\(a-1)\ell&2z\end{pmatrix}.
\]
Its eigenvalues $z(a+1)\pm(a-1)$ are positive since $m^2>a$. Hence
\[
 \op{W}_1=\frac{2z(a+1)}{[2(m^2-1)]^p}
 > 2z(2^{-p}+2^{-17p})>3.9973.
\]
Here $\op{\cdot}_1$ denotes the trace norm. All decimal lower bounds in these two examples
follow by substituting $r=0.99993068$ for $2^{-p}$ in lower bounds increasing in
$2^{-p}$. The script \texttt{anc/finite105.py} checks $2r^{10000}<1$ and the resulting
rational inequalities by integer arithmetic.

\subsubsection{A geometric grid of Gaussian norms}
For $0\le j<100$ take $h_j=512^{-2j}=N((1+i)^{18j})^{-1}$, where $N(w)=|w|^2$.
Set $H=\diag(h_j)$ and
\[
 c=124/125,\qquad Z_{ij}=c\,\frac{2\sqrt{h_i h_j}}{h_i+h_j},\qquad u_j=\sqrt{2c h_j}.
\]
Then $HZ+ZH=uu^*$. The diagonal is $c$, and the sum of the absolute
off-diagonal entries in each row is bounded by $4c\sum_{t\ge1}512^{-t}=4c/511$.
In particular $bI<Z<0.9998I$ with $b=123/125$. Define
\[
 L=(I-Z^2)^{1/2},\qquad D=L(I+Z)^{-1},\qquad K=DHD,\qquad
 J=\begin{pmatrix} Z&L\\L&-Z\end{pmatrix}.
\]
The matrix $J$ is a self-adjoint unitary. For $T=\diag(H,-K)$ and $S=-JTJ$,
the identities $LD=I-Z$ and $L=(I+Z)D$ give
\[
 TJ+JT=\binom I D uu^*(I,D),\qquad J\binom I D=\binom I D .
\]
Consequently $T-S=(TJ+JT)J$ is positive of rank one. Since
$2^{-14}I<D^2=(I-Z)(I+Z)^{-1}<I$,
\[
 \op{T-S}\le2\op{u}^2<4c/(1-512^{-2})<4 .
\]
\subsubsection{Every output singular value is large}
We have $2^{-1796}I\le K\le I$ since $h_{99}=2^{-1782}$.
Writing $E=\diag(I,-I)$ gives $\op{\phi_p(T)-E}\le1-2^{-1796p}$. Now
$EJ+JE=2\diag(Z,Z)$, while $FJ=\phi_p(T)J+J\phi_p(T)$. The triangle
inequality for the operator norm and the lower bound on $Z$ yield
\[
 s_{200}(W)>\frac{2(b-1+2^{-1796p})}{4^p}>1.7336 .
\]
\subsubsection{A sharper estimate for the sum}
Let $A=\tr H^p=\sum_{j=0}^{99}2^{-18jp}$. The matrices $K$ and
$H^{1/2}D^2H^{1/2}$ have the same eigenvalues. The latter dominates $2^{-14}H$,
so $\tr K^p\ge2^{-14p}A$ by the min--max principle.
As $H$ is diagonal, $\tr(H^pZ)=cA$ exactly. Using trace duality and
$\tr(K^pZ)\ge b\tr K^p$ gives
\[
 \op W_1\ge\frac{\tr(FJ)}{\op{T-S}^p}
 =\frac{2\tr((H^p+K^p)Z)}{\op{T-S}^p}
 >\frac{2(c+b\,2^{-14p})A}{4^p}>371.53 .
\]

\subsection{Different coefficients on the two half-lines}

For \(a,b\in\C\), write
\(f_\theta(t)=a(t_+)^\theta+b((-t)_+)^\theta\) on \(\R\).
Let \(D_{p,q,k}(a,b)\) denote the supremum in \eqref{e:quasi}
with \(f_\theta\) in place of \(\phi_\theta\).

\begin{cor}\label{c:coef}
For fixed \(q>0,a,b\), uniformly in \(k\),
\[
 pD_{p,q,k}(a,b)
  =2|a-b|^q\GG_q(pk/2)+O_{q,a,b}(p^{\eta_q}).
\]
The same estimate holds for ordinary differences and for
their restriction to real symmetric pairs with a positive
rank-one difference. In particular, \(t\mapsto(t_+)^\theta\)
on self-adjoint inputs has full power-sum constant asymptotic
to \(2\MM_q/p\). For \(q=1\) this is \(1/(\pi p)+O(1)\).
\end{cor}

\begin{proof}
The output equals \((a-b)F/2+(a+b)E/2\) in the notation
of Section~\ref{s:up}. By \eqref{e:smallE}, the scaled power
sum \(p\pow{q,k}{E}/Q_k\) is \(O_q(\max(p,p^q))\).
For \(q>1\) take the \(q\)-th root and use the uniform
boundedness of the scaled norms for \(F\). For \(q\le1\)
use subadditivity of the power sums. This gives the stated
error in both directions for each of the three suprema.
For \(q=1\) the unscaled contribution of \(E\) divided by
\(Q_k\) is bounded. Use Theorem~\ref{t:full}.
\end{proof}

The positive part here allows spectra on both sides of zero.
If both inputs are positive the entire difference is of the
form \(E\), and \eqref{e:smallE} applies directly.

\section{Passage to operators and remaining questions}\label{s:last}

The estimates hold for bounded operators between Hilbert spaces
with \(s_j\) the approximation numbers.
Here are details for Theorems~\ref{t:syl} and \ref{t:all}.
First suppose that the two self-adjoint coefficients have finite
spectra. Choose finite-dimensional left and right spaces that
capture the first \(k\) singular values of the target to arbitrary
accuracy. Such spaces exist by the min--max characterization,
using a finite family of test spaces for the first \(k\)
positions and their images. Enlarge the spaces by taking all
images under the respective spectral projections. They now
reduce the coefficients. Compress \(X\) or \(U\) between
them. The right side compresses exactly, and its approximation
numbers can only decrease. Next approximate bounded self-adjoint
coefficients in norm by step functions of themselves, preserving
any spectral lower bounds. The individual estimate
\eqref{e:individual} passes to the limit by continuity, so
\eqref{e:rank} follows for the original right side of rank
at most \(r\). This avoids any assumption about the ranks
of the approximating right sides.

For the Mazur maps, take projections of finite rank in the
domain and range tending strongly to the identity. Compress
\(A\) and \(B\) between the corresponding spaces.
The corresponding self-adjoint dilations, extended by zero,
converge strongly, and so do their
continuous signed powers by polynomial approximation on a
fixed bounded interval. On every fixed finite test space
convergence is uniform. The input \(A-B\) compresses exactly,
so the finite-matrix bound passes to each partial sum.
For nonseparable spaces take the net of finite-dimensional
subspaces. Increasing \(k\) proves the full sum estimates
when the right side is finite. Finite matrices embed in these
spaces, giving the same suprema across all dimensions.

The error exponent in \eqref{e:add} comes from a choice of
interval lengths and the cost of comparing the two reflected
blocks. The best uniform remainder is open. For the full
trace norm it remains to decide whether the difference
\(C_{p,1,\infty}-2/(\pi p)\) has a limit. The absolute power
in \eqref{e:smallE} has a smaller scale. Its leading constant
requires a separate analysis.

The thirteen checks in \texttt{anc/} reproduce the table and
test the reflection identity, inertia counts, allocation of positions,
supporting lines, elliptic moments, the row normalization of
Section~\ref{s:nogap} and the finite examples of Section~\ref{s:finite}.
The proofs are independent of these computations.

\section*{Contributions and AI assistance}
Rui Hao directed the research on small-exponent Mazur maps and selected the problems studied here.

ChatGPT and Codex assisted with the mathematical arguments, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}